\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-third paper in the series \emph{Complex Geometry of Integers}.}

\hypersetup{pdftitle={CGI 63 — The Cost of Measurement Noise in Optimal Quadrature on a Strip}}
\newcommand{\rvar}{\varrho}

\newcommand{\PP}{\mathcal P}

\newcommand{\B}{\mathcal B}
\title[CGI 63 --- Measurement noise in optimal quadrature]{CGI 63 --- The Cost of Measurement Noise\\ in Optimal Quadrature on a Strip}
\begin{document}
\begin{abstract}
We determine the increase in the minimax integration error caused by
bounded errors in real samples of a weighted strip function. For
absolute error \(\delta\), the increase is asymptotic to \(2\delta\)
times the smaller of two lengths, one set by the sample budget and
one by the tail of the weight. This holds along every joint limit,
including errors too small to change the leading term of the noiseless
problem. A spatially varying tolerance gives a local version of the
formula. The weights acting on the original samples in every optimal
noiseless real rule converge after rescaling to Lebesgue measure.
For errors proportional to the known weight we also give a finite
minimization formula and prove uniqueness of the nodes for smooth
log-concave weights.
\end{abstract}
\maketitle

\section{Two ways to measure the same integral}

Let \(h\) be analytic on the unit disk with \(\|h\|_\infty\le1\).
The substitution \(u=\tanh x\) gives
\[
 \int_{-1}^{1} h(u)\dd u=\int_\R f(x)\dd x,\qquad
 f(x)=(1-u^2)h(u).
\]
With exact readings of either function we can recover the other
at the corresponding point. An absolute error in \(f(x)\) is
multiplied by \(1/(1-u^2)\) when we recover \(h(u)\). At \(u=0.99\)
this factor is \(10000/199\approx50.25\).

The effect on the integral depends on the sampling rule. Allow at
most \(n\) readings at freely chosen sites and give each reading the
absolute tolerance \(\delta_n=\exp(-\pi\sqrt n)\). Let \(E_n\) be the
minimum worst-case error for exact data. For each measurement model
write \(E_n^{\rm noisy}\) for the corresponding optimum with errors.
As \(n\to\infty\) we obtain
\[
\begin{array}{lcc}
\toprule
\text{Quantity measured} & E_n^{\rm noisy}-E_n
   \ \text{(leading term)} & \displaystyle\lim_{n\to\infty} E_n^{\rm noisy}/E_n\\
\midrule
 h(u) & 2\delta_n & 1\\
 f(x) & \pi\sqrt n\,\delta_n & 9/8\\
\bottomrule
\end{array}
\]
Thus measuring \(f\) increases the optimal worst-case error by
\(12.5\%\) in the limit. For direct readings of \(h\) the relative
increase tends to zero. Example~\ref{ex:disknoise} derives both
ratios from the noise increments proved here and the exact-data
asymptotic formula in \cite[Eq.~(1.1)]{Sharp}.

\subsection{The two lengths}

For a quadrature rule \(\sum_i v_i f(y_i)\), a change of at most
\(\delta\) in each reading can move the result by
\(\delta\sum_i|v_i|\). When the nodes are free, an algorithm may
instead move them, use fewer samples, or change its output as it
observes the data. We determine the smallest possible increase in the worst-case
error over all these choices.

Fix \(d>0\), write \(\lambda=\pi/(2d)\), and take
\[
 S_d=\{z\in\C:|\operatorname{Im}z|<d\},\qquad
 f(x)=w(x)H(x),\qquad H\in H^\infty(S_d),\quad \norm H_\infty\le1 .
\]
The known weight \(w\) is continuous, positive and integrable on
\(\R\). Only \(H\) needs an analytic extension. The target is
\(I(f)=\int_\R f(x)\dd x\). An algorithm chooses at most \(n\)
real sites, one at a time, and receives \(f(y_i)+e_i\).
The sites and the answer are deterministic functions of previous
information. Errors are complex and may vary arbitrarily within
the specified bounds. We minimize worst-case absolute error over
all such algorithms. Denote the optimum for exact readings by \(E_n\).

For asymptotic results we assume that, for some \(\beta>0\),
\begin{equation}\label{e:V}
 \lim_{|x|\to\infty} w(x)\ee^{V(x)}=c\in(0,\infty),\qquad
 V(x)=
 \begin{cases}
 \beta\sqrt{1+x^2},&\rho=1,\\
 (\beta|x|)^\rho,&\rho>1,\\
 2\beta\cosh(\gamma x),&0<\gamma\le\lambda .
 \end{cases}
\end{equation}
Call the first two cases SE and the last DE. In particular \(w\)
need not be even. For \(0\le x<L\) put
\[
 K(x)=-2\log|\tanh(\lambda x/2)|,\quad
 D_L(x)=\left(1-\frac{\sinh^2(\lambda x)}{\sinh^2(\lambda L)}\right)^{-1/2},
 \qquad Z_L=\int_0^L D_L(x)\dd x .
\]
Extend \(K\) evenly to the line and \(D_L\) evenly to \((-L,L)\).
The first length \(L_n\) is the unique minimizer in
\begin{equation}\label{e:level}
 M_n=\min_{L>0}\frac1{Z_L}\int_0^L
                (V(x)+nK(x))D_L(x)\dd x .
\end{equation}
For small \(\delta>0\) the second length \(R_\delta>0\) solves
\(V(R_\delta)=\log(1/\delta)\). Set \(R=\min(L_n,R_\delta)\).

\begin{thm}\label{t:main}
Suppose \eqref{e:V} holds. Let \(q\) be continuous on \(\R\) with
\(0<\inf q\le\sup q<\infty\). Write \(E_{n,q}(\delta)\) for the
minimax error under \(|e_i|\le\delta q(y_i/R)\). Then
\begin{equation}\label{e:cost}
 E_{n,q}(\delta)-E_n
       \sim \delta R\int_{-1}^1 q(t)\dd t
 \qquad(n\to\infty,\ \delta\downarrow0).
\end{equation}
The two limits may be coupled arbitrarily. In particular for constant
tolerance \(\delta\) the increment is asymptotic to
\(2\delta\min(L_n,R_\delta)\).

Every optimal noiseless linear rule with real coefficients acting on
\(f\) has positive coefficients, and for every \(\phi\in C(\R)\),
\begin{equation}\label{e:measure}
 \frac1{L_n}\sum_{i=1}^n v_i\phi(y_i/L_n)
       \longrightarrow \int_{-1}^1\phi(u)\dd u.
\end{equation}
In particular \(\sum_i v_i\sim2L_n\). The assertions also hold
for functions and errors real on the real line.
\end{thm}

For instance, if \(V(x)=\beta\sqrt{1+x^2}\), then
\(L_n\sim\sqrt{2\pi dn/\beta}\) and
\(R_\delta\sim\beta^{-1}\log(1/\delta)\).
If \(R_\delta\) is much smaller than \(L_n\), a shorter rule attains
the upper bound. At the opposite extreme, even a small relative
uncertainty in \(E_n\) could exceed the entire increment. We keep
\(E_n\) itself in the lower bound by adding an analytic perturbation
to the exact zero-data test.

For a second error model write \(Q_n(r)\) for the optimum under
\(|e_i|\le r w(y_i)\). This gives readings of \(H\) with absolute
error \(r\) after division by the known weight. Set
\[
 W=\int_\R w,\qquad b_y(z)=\tanh(\lambda(z-y)/2),\quad
 B(z)=\prod_{i=1}^n b_{y_i}(z),\quad P=B^2 .
\]

\begin{thm}\label{t:exact}
For every continuous positive integrable \(w\) and \(0\le r<1\),
\begin{equation}\label{e:exact}
 Q_n(r)=rW+(1-r^2)F_n(r),\qquad
 F_n(r)=\min_{\boldsymbol y\in\R^n}
     \int_\R w(x)\frac{P(x)}{1+rP(x)}\dd x .
\end{equation}
Each minimizing set consists of distinct finite points and carries a
positive optimal linear rule. Its real weights are unique for those
sites. If \(-\log w\) is convex and \(C^1\), the ordered minimizing
set is unique. For \(r\ge1\), \(Q_n(r)=W\).
\end{thm}

In particular \(F_n(0)=E_n\). Since
\(E_n/(1+r)\le F_n(r)\le E_n\), we have the finite bounds
\[
 r(W-E_n)\le Q_n(r)-E_n\le rW,\qquad 0\le r\le1.
\]
For the normalized model the coefficients act on \(H\).
Equation~\eqref{e:measure} concerns the coefficients after conversion
to readings of \(f\).

\subsection*{Relation to earlier work}
Osipenko developed optimal formulas for bounded analytic functions
\cite{Os} and treated inaccurate values on a periodic strip and on
an ellipse with the Chebyshev weight \cite[Theorems 5 and 6]{O95}.
The disk automorphism of a squared product and the boundary support
argument used below have antecedents in that work. The noiseless
extremal problem for weighted strips appears in \cite{TOS}.
Goda, Kazashi and Tanaka \cite{GKT} study lower bounds for exact
samples. Finite noiseless uniqueness on the disk diameter is treated
in \cite{RH}. Our mixed derivative identity deals with the factor
created by \(r>0\).

The main issue here is absolute error on a nonperiodic line. We use
the continuous equilibrium of \cite[Section~3]{Sharp}.
Sections~\ref{s:field}--\ref{s:cells} derive all the estimates needed
for Theorem~\ref{t:main}, including a two-sided bound for \(E_n\).
Only the comparisons in Section~\ref{s:comparison} use the sharp
noiseless equivalent from that paper.

\section{Exact recovery with errors scaled by the weight}\label{s:exact}

Map the strip onto the disk by \(t=\tanh(\lambda x/2)\). Write
\(u_i=\tanh(\lambda y_i/2)\) and let \(\mu\) be the image of
\(w(x)\dd x\) on the diameter. We retain \(H,B,P\) in disk
coordinates and write \(b_i(t)=(t-u_i)/(1-u_i t)\).

\subsection{Zero readings and a support formula}
For the sites visited on a path of all zero readings, pad the list
to \(n\) sites if necessary. Both signs of
\[
 H_*=\frac{r+P}{1+rP}
\]
are admissible, with identical zero readings after noise. Their
integrals give the lower bound \eqref{e:exact} for every algorithm. The path comparison uses half the distance
between the two integrals, so the output can be nonlinear.
For \(r\ge1\) use \(\pm1\) and return zero.

The objective extends continuously to the closed diameter in every
coordinate by domination. A site at an endpoint contributes a
factor of modulus one. Moving it inside strictly lowers the integral,
as does adding a new finite site. To split two coinciding sites
first send their common value to zero by a real disk automorphism.
Placing them at \(\pm h\) replaces their squared product by
\(((t^2-h^2)/(1-h^2t^2))^2\). Its derivative in \(h^2\) at zero is
\(-2t^2(1-t^4)\). The remaining factors are positive almost
everywhere and the outer function \(p\mapsto p/(1+rp)\) has
positive derivative. This excludes collisions. In particular an
optimal algorithm uses all \(n\) distinct sites on its zero path.

Fix a minimizer, put \(D=1+rP\), and define
\[
 C(z,t)=\frac{1-t^2}{(z-t)(1-tz)}.
\]
Stationarity in \(u_i\) gives
\begin{equation}\label{e:stat}
 \int \frac{P(t)}{D(t)^2}C(u_i,t)\dd\mu(t)=0 .
\end{equation}
On the unit circle \(|H_*|=1\) and \(D^2/P=|D|^2\overline{H_*}\).
First take a disk function \(H\) extending across the circle with
\(\norm H_\infty\le1\). The real part of
\(D^2(H-H_*)/P\) is nonpositive there. Integrate against
\(C(z,t)\dd z/(2\pi\ii)\), the positive Poisson measure at \(t\),
multiply by \(P(t)/D(t)^2\), and integrate in \(t\).
The residue at \(t\) contributes \(H(t)-H_*(t)\) after multiplication.
At the double pole \(u_i\) all terms involving \(C(u_i,t)\)
vanish by \eqref{e:stat}. The derivative of \(C\) gives
\begin{align}
 \operatorname{Re}\int (H-H_*)\dd\mu
   &\le\sum_i a_i\operatorname{Re}(H(u_i)-r),\label{e:support}\\
 a_i&=-\frac1{B'(u_i)^2}
    \int\frac{P(t)}{D(t)^2}\,\partial_z C(u_i,t)\dd\mu(t)>0 .
 \label{e:weight}
\end{align}
Indeed the numerator of \(-\partial_z C(u_i,t)\) is
\((1-t^2)(1-2tu_i+t^2)>0\) over a squared denominator.
The factor \(P\) cancels the singularity at \(t=u_i\).
Dilation \(H(z)\mapsto H(sz)\), \(s\uparrow1\), gives
\eqref{e:support} in general. With normalized errors of modulus at
most \(r\), positivity absorbs their worst real parts in
\eqref{e:support}. Rotating the function and errors together
gives the modulus bound \(\int H_*\dd\mu\). The rule on \(f\)
has coefficients \(v_i=a_i/w(y_i)\), proving attainment.

For uniqueness of real weights keep the normalized errors equal to
\(-r\), put \(B_i=B/b_i\), and replace \(P\) in \(H_*\) by
\[
 P_\tau=B_i^2\frac{b_i^2+\tau}{1+\tau b_i^2},\qquad
 -1<\tau<1.
\]
Only the \(i\)-th reading can change. At \(\tau=0\) the signed
error attains its maximum, so its derivative vanishes. Hence
\[
 a_i=\frac1{B_i(u_i)^2}\int
      B_i^2(1-b_i^4)(1+rP)^{-2}\dd\mu .
\]
Any optimal fixed rule must minimize the zero-path bound. This
proves weight uniqueness for each such set.

At \(r=0\), apply the same residue identity directly to \(G/P\)
without taking real parts. Returning to strip coordinates gives,
for bounded analytic \(G\) continuous up to the two sides,
\begin{align}
 \left|\int_\R wG-\sum_i a_i G(y_i)\right|
     &\le \int_\R w(x)B(x)^2\,\PP|G|(x)\dd x,\label{e:local}\\
 \PP|G|(x)&=\frac{\lambda}{2\pi}
       \int_\R\frac{|G(t+\ii d)|+|G(t-\ii d)|}
                      {\cosh(\lambda(t-x))}\dd t .\notag
\end{align}
The density follows by mapping \(x\) to the disk center and
differentiating boundary angle on each side. Radial limits at the
two exceptional ends do not affect the integral.

\subsection{Uniqueness of ordered sites}
Write \(U=-\log w\), assume \(U\) is convex and \(C^1\), and work
in strip coordinates. For \(s_i=\lambda(x-y_i)\) let
\[
 q_i=\tanh(s_i/2),\quad \psi_i=-2\lambda/\sinh s_i,\quad
 A=P/(1+rP)^2 .
\]
At any distinct stationary vector, \(\int w A\psi_i=0\).
For \(i\ne j\) the \(ij\)-entry of the Hessian of
\(\int wP/(1+rP)\) is the integral against \(wA\) of
\((1-rP)\psi_i\psi_j/(1+rP)\). With \(a=q_i,\ b=q_j\),
\begin{equation}\label{e:mix}
 \frac{1-rP}{1+rP}\psi_i\psi_j
 -\frac{2\lambda(\psi_i-\psi_j)}{\sinh(s_i-s_j)}
 =
 -\frac{2\lambda^2(1-a^2)(1-b^2)}{1-ab}
       \frac{1+rP/(ab)}{1+rP}.
\end{equation}
This follows by writing
\(\sinh(s_i-s_j)=2(a-b)(1-ab)/((1-a^2)(1-b^2))\).
The subtracted term integrates to zero. Since \(P\le a^2b^2\),
the right side is strictly negative almost everywhere. Products
with \(A\) at a node are understood by continuity.

Translation of all coordinates and integration by parts give
the \(i\)-th row sum, on a finite interval \([l,h]\), as
\[
 (wA\psi_i)(l)-(wA\psi_i)(h)
       -\int_l^h w A\psi_i\,\big(U'(x)-U'(y_i)\big)\dd x.
\]
Interior sites give positive endpoint terms and a nonnegative
integral contribution. On the full line the endpoint terms vanish
and the integral contribution is positive since \(U'\) cannot be
constant. Integrability and log-concavity imply \(w(\pm\infty)=0\)
and \(\int|w'|<\infty\). Thus every distinct stationary vector has
a positive definite Hessian by strict diagonal dominance.

On a finite interval any site at or beyond an endpoint has a
nonzero first derivative pointing to improvement inward. On each
compact parameter segment \(0\le r\le r_*<1\) the ordered distinct
stationary vectors form a compact family. Indeed, a collision in a
limit would have a positive semidefinite limiting Hessian, contrary
to the splitting direction already computed at a stationary point.
By local continuation and compactness the number of ordered
stationary vectors is finite and constant.

At \(r=0\) deform each factor to
\((2/\sigma)\tanh(\sigma(x-y_i)/2)\), down from \(\sigma=\lambda\)
to zero. For \(\sigma>0\) this only changes the scale and a positive
constant in the preceding argument. At zero the objective is
\(\int wp^2\), with \(p(x)=\prod_i(x-y_i)\). For distinct sites
the polynomials \(p/(x-y_i)\) span degree at most \(n-1\).
Stationarity selects the monic orthogonal polynomial, with \(n\)
simple interior roots by the sign-change argument. The Gram matrix
of these variations is positive definite and the second variations
of \(p\) have degree at most \(n-2\), hence are orthogonal to \(p\).
Splitting a repeated root again gives a negative second variation.
The same continuation therefore gives exactly one ordered vector.

Finally, two different stationary vectors on the line would give
disjoint closed balls in the ordered chamber on which each center
has lower value than the entire boundary. Truncation converges
uniformly since \(P/(1+rP)\le1\). Both balls would then yield
interior stationary points for the same long interval. This
contradiction completes Theorem~\ref{t:exact}.

\begin{ex}[Two samples on a diameter]\label{ex:two}
Take \(d=\pi/4,\ w(x)=\operatorname{sech}^2x\). In disk coordinates
one integrates against \(\dd t\) on \((-1,1)\). By symmetry and
uniqueness the sites are \(\pm p\). The following intervals are open.
\[
\begin{array}{c|ccc}
r&0&1/2&3/4\\ \hline
10^6 p &(547996,547997)&(522745,522746)&(512746,512747)
\end{array}
\]
Here is a rational check. Put \(X=t^2,\ A=p^2,\ C=1+rA^2\) and
\(T=(2A(1+r)X-(A^2+r)X^2)/C\). The derivative of the objective
in \(p\) equals
\[
 -\frac{8p}{C^2}\int_0^1
      \frac{(X-A)(1-AX)(1-X^2)}{(1-T)^2}\dd t .
\]
At each listed endpoint \(0\le T\le3/5\) on \(0\le X\le1\)
by the quadratic maximum. Replace \((1-T)^{-2}\) by
\(\sum_{j=0}^{64}(j+1)T^j\). The numerator has modulus at most
one and the omitted integral has modulus below \(10^{-11}\).
Integrating \(X^j\) as \(1/(2j+1)\) gives integral signs \(+,-\)
at the lower and upper endpoints with margins exceeding \(10^{-9}\)
after the tail allowance. The file \texttt{two\_nodes.py} implements
these six rational sums. Reflection makes a stationary point of the
symmetric restriction stationary in both variables. This certifies
three positions without assuming a monotonicity law.
\end{ex}

\section{The continuous field and its edge}\label{s:field}

Throughout the rest of the paper assume \eqref{e:V}. Comparison
constants may depend on the fixed weight and strip. Write
\(L=L_n,\ M=M_n,\ m=V'(L)\), and use
\[
 a(h)=\begin{cases}
       \sqrt{h(1+h)},&\text{SE},\\
       \min(1,\sqrt h),&\text{DE}.
       \end{cases}
\]
The letter \(a\) here denotes a density profile, distinct from the
normalized coefficients \(a_i\).

\begin{lem}\label{l:equil}
For each real \(n>0\) the minimum \eqref{e:level} is unique.
There is an even density \(\rvar=\rvar_L\) of mass \(n\) supported
on \([-L,L]\) with \(V+K*\rvar=M\) there. For large \(L\),
\begin{equation}\label{e:rho}
 \rvar(x)\asymp m\,a(L-|x|),\qquad |x|<L .
\end{equation}
On \(J_\eps(L)=\{x:\eps L\le |x|\le(1-\eps)L\}\),
\(0<\eps<1/2\), its minimum tends to infinity and
\(|\rvar'|\le C_\eps\rvar\). Outside the support,
\(\Psi(s)=(V+K*\rvar)(L+s)-M\) satisfies
\begin{equation}\label{e:outside}
 \Psi(s)\asymp ms^{3/2}\quad(0<s\le1),\qquad
 \Psi(s)\gtrsim ms\quad(s\ge1).
\end{equation}
\end{lem}
\begin{proof}
Set \(X=\sinh(\lambda x),\ A=\sinh(\lambda L)\). A layer
\(\dd\mu_s(x)=\mathbf1_{\{|X|<s\}}\dd x/(\pi\sqrt{s^2-X^2})\)
has constant \(K\)-potential on its support. For \(x>0\),
\[
 (K*\mu_s)'(x)
   =-2\,\operatorname{pv}\int_{-s}^s
           \frac{\dd T}{\pi\sqrt{s^2-T^2}(X-T)}
   =\begin{cases}0,&0<X<s,\\
                  -2/\sqrt{X^2-s^2},&X>s .
     \end{cases}
\]
Start with the derivative kernel
\(-2\lambda/\sinh(\lambda(x-y))\) and set \(T=\sinh(\lambda y)\).
Indeed the transformed kernel after removing \(-2\) is
\[
  \frac{X+\cosh(\lambda x)T/\sqrt{1+T^2}}{X^2-T^2}
   =\frac1{X-T}
      +\frac{T}{\sqrt{1+T^2}\big(\cosh(\lambda x)+\sqrt{1+T^2}\big)}.
\]
The second term is odd in \(T\). Substituting \(T=s\cos\theta\)
and then \(\tan(\theta/2)\) gives the displayed integral.
In the interior subtracting the local constant density justifies
the principal value. The logarithmic potential stays continuous at
the integrable square-root edges.

Define
\[
 F(t)=V'(\operatorname{arsinh}(t)/\lambda),\qquad
 g(s)=\frac{s}{\pi}\int_0^s\frac{F'(t)}{\sqrt{s^2-t^2}}\dd t,
 \qquad \rvar_L(x)\dd x=\int_0^A g(s)\dd\mu_s(x)\dd s .
\]
The density is a positive mixture of the layers. Interchanging the
two integrals and using \(F(0)=0\) gives the Abel inversion
\[
 2\int_0^X\frac{g(s)}{\sqrt{X^2-s^2}}\dd s=F(X),\qquad
 \int_t^X\frac{s\dd s}{\sqrt{(X^2-s^2)(s^2-t^2)}}=\frac\pi2.
\]
The second identity, obtained by setting \(v=(s^2-t^2)/(X^2-t^2)\),
evaluates the inner integral in the first.
The singularity of \(F'\) at zero for \(1<\rho<2\) is integrable.
Integrate each layer's exterior derivative first and interchange
nonnegative integrals for the drop of its potential. The negative
derivative of \(K*\rvar_L\) on the right half-line is exactly the
last integral with upper limit \(\min(X,A)\). Thus the sum with
\(V\) is constant inside and strictly increasing outside.

The three fields satisfy \(F(s/2)\asymp F(s)\),
\(0\le sF'(s)\le C F(s)\), and \(|sF''(s)|\le C F'(s)\) for \(s>0\).
Splitting the integral for \(g\) at \(s/2\) gives \(g(s)\asymp F(s)\).
The substitution \(t=s\sin\theta\) gives \(|sg'(s)|\le Cg(s)\).
In
\[
 \rvar_L(x)=\frac1\pi\int_{|X|}^A\frac{g(s)}{\sqrt{s^2-X^2}}\dd s
\]
put \(s=\sinh(\lambda u)\). For \(u\ge2\) the integrand with the
Jacobian is comparable to \(V'(u)(1+(u-|x|)^{-1/2})\).
The contribution below 2 is bounded, since \(g(s)=O(s^\alpha)\)
near zero for some \(\alpha>0\), splitting at \(2|X|\).
For SE, \(V'(u)\lesssim m\) and on the final half of the interval
it is comparable to \(m\). For DE integrate
\(m\ee^{-\gamma(L-u)}(1+(u-|x|)^{-1/2})\),
splitting at the midpoint for \(L-|x|>1\).
This proves \eqref{e:rho}. On \(J_\eps(L)\) differentiate instead
after setting \(s=|X|\cosh v\). The upper limit
\(\operatorname{arcosh}(A/|X|)\) has bounded derivative there, so
its contribution is \(O(g(A))=O_\eps(\rvar_L(x))\).
The integral term is bounded in the same way using \(|sg'(s)|\).

The mass \(n(L)\) increases continuously from zero to infinity
by the positive mixture, \(\mu_s(\R)\le1/\lambda\), and
\eqref{e:rho}. Choose the length for which \(n(L)=n\).
Normalize the layer at \(\sinh(\lambda R)\) to a probability
\(\nu_R\) of density \(D_R/(2Z_R)\). Its potential is maximal
on \([-R,R]\). Hence, denoting the constant on the support by \(M\),
\[
 M\le \int (V+K*\rvar_L)\dd\nu_R
     \le \int V\dd\nu_R+n(K*\nu_R)(0).
\]
Equality holds throughout for \(R=L\). For \(R>L\) the first
inequality is strict, and for \(R<L\) the second is strict.
This identifies \eqref{e:level}.

Finally \(k(h)=2\lambda/\sinh(\lambda h)\) satisfies
\(\int_0^{2L}k(h)\rvar(L-h)\dd h=m\), by exterior differentiation
at the edge and the inversion at \(X=A\). Thus
\[
 \Psi'(s)=V'(L+s)-m+
    \int_0^{2L}(k(h)-k(h+s))\rvar(L-h)\dd h .
\]
For \(0<s\le1\) the first difference is between 0 and \(Cms\).
On \(0<h<1\) the integral is comparable to
\(m\int_0^1 s\,\dd h/(\sqrt h(h+s))\asymp m\sqrt s\).
Beyond 1 the kernel difference is \(O(s\ee^{-\lambda h})\)
and the density is \(O(m(1+h))\). For \(s\ge1\),
\(k(h+s)\le\ee^{-\lambda s}k(h)\). Integration gives
\eqref{e:outside}.
\end{proof}

\begin{lem}\label{l:scales}
Regarding \(n\) as continuous,
\begin{equation}\label{e:slope}
 \frac{\dd M_n}{\dd n}=\frac1{Z_L}\int_0^L K D_L
    \sim\frac{\pi d}{L},\qquad
 \frac{\dd n}{\dd L}\asymp mL,\qquad
 \frac{\dd M}{\dd L}\asymp m .
\end{equation}
In particular \(M_n-M_{n-1}=o(1)\). In the two cases,
\begin{align*}
 \mathrm{SE}:\quad&
 M\sim(\beta L)^\rho,\qquad
 L\sim\left((1+1/\rho)\pi dn/\beta^\rho\right)^{1/(\rho+1)},\\
 \mathrm{DE}:\quad&
 M\asymp\ee^{\gamma L},\qquad L\sim\gamma^{-1}\log M
                              \sim\gamma^{-1}\log n.
\end{align*}
For fixed \(\eps>0\), \(\int_{|x|>(1+\eps)L}w(x)\dd x=o(\ee^{-M})\).
\end{lem}
\begin{proof}
We have \(Z_L=L+O(1)\) and \(\int_0^L D_L\log D_L=O(1)\).
Indeed \(D_L(L-h)\lesssim h^{-1/2}\) for \(0<h<1\), and
\(D_L(L-h)-1=O(\ee^{-2\lambda h})\) for \(1\le h\le L\).
Consequently \(\int_0^L K D_L\to\int_0^\infty K=\pi d\),
by expanding \(K(x)=4\sum_{j\ge1,\ j\ {\rm odd}}\ee^{-j\lambda x}/j\).
Comparing \eqref{e:level} at the minimizing lengths for \(n\)
and \(n+\Delta n\) bounds its difference quotient by the two
corresponding slopes. Continuity yields the first identity.
The mixture gives \(n'(L)=g(A)\lambda\cosh(\lambda L)\,2Z_L/(\pi A)\).
This proves \eqref{e:slope}.

At the edge \(M=V(L)+O(m)\) by \eqref{e:rho} and the integrability
of \((1+h)K(h)\). Also \(n\asymp L^{\rho+1}\) or
\(n\asymp L\ee^{\gamma L}\), by integration of \eqref{e:rho}.
For SE, \(\int_0^L V D_L/Z_L\sim V(L)/(\rho+1)\).
Substitution into \eqref{e:level} gives the stated constant.
The tail assertion follows by convexity, since
\(\liminf V((1+\eps)L)/M>1\).
\end{proof}

\section{Two positive analytic tests}\label{s:cells}

Put \(p(x)=\int_{-L}^x\rvar(t)\dd t\) on the support, and pull the
unit intervals in \([0,n]\) back by \(p\) to form cells \(I\).
Define a product of cell averages
\[
 U_n(z)=\prod_I\int_I b_y(z)^2\rvar(y)\dd y .
\]
For \(\theta=0,1/2\) cut \([0,n]\) instead at
\((\theta+\Z)\cap(0,n)\), keeping both end pieces. Let \(z_I\)
be the center of mass of each resulting cell in the original
coordinate. Put
\[
 P_\theta(z)=\prod_I b_{z_I}(z)^2,\qquad
 A_n(z)=\tfrac12(P_0(z)+P_{1/2}(z)).
\]
The two products in \(A_n\) have \(n\) and \(n+1\) sites. These
functions serve as analytic tests. All have strip norm at most
one and are nonnegative on the line.

\begin{lem}\label{l:products}
With \(T=K*\rvar\), for every real \(x\),
\begin{equation}\label{e:products}
 \ee^{-T(x)}\le U_n(x)\le C\ee^{-T(x)},\qquad
 0\le A_n(x)\le C\ee^{-T(x)}.
\end{equation}
For each fixed \(0<\eps<1/2\),
\begin{equation}\label{e:flat}
 w(x)A_n(x)=(2c+o(1))\ee^{-M}
                \quad\text{uniformly on }J_\eps(L).
\end{equation}
\end{lem}
\begin{proof}
Jensen's inequality on each unit cell proves the lower bound.
For a cell at distance \(b\) from \(x\), of length \(\ell\),
its normalized density is at most \(C/\ell\). Indeed the tent
\(L-|y|\) is concave, and on at least half the interval it is at
least half its maximum. Use \eqref{e:rho} and \(a(h/2)\ge a(h)/2\).
For \(b\le\ell\le1\) the normalized average of \(K(x-y)\) is at
most \(-2\log\ell+C\), by scaling the logarithm. Both the average
of \(b_y(x)^2\) and its value at the centroid are at most
\(C\ell^2\). For \(b\le\ell,\ \ell>1\) use \(K\in L^1\).
These estimates bound the logarithm of the ratio to the continuous
factor from above even if a centroid value is zero.

For \(b>\ell\) the oscillation of \(K\) on the cell is
\(O(\ell/b)\). Expanding the centered exponential through first
order bounds the logarithmic discrepancy for the average by
\(C(\ell/b)^2\). For a centroid, use the vanishing first moment
and \(|K''(v)|\le C/v^2\) to obtain the same bound in absolute
value. On a partial cell normalizing the mass only increases the
continuous potential, so its upper bound for the ratio also suffices.

Here are details of summability. On either half of the support
number full cells from the exterior inwards. If \(u_i\) is the
distance of the inner end of cell \(i\) from the exterior edge,
then by \eqref{e:rho}
\[
 i\asymp m u_i a(u_i),\qquad
 \ell_i\asymp (m a(u_i))^{-1}.
\]
An initial half cell changes only the constants. For \(i\le j\)
it follows that \(1\lesssim\ell_i/\ell_j\lesssim\sqrt{j/i}\),
since \(a\) is increasing and \(a(h)/h\) is nonincreasing.
Project \(x\) onto the union of these full cells and let \(k\)
index the containing cell. Count the cell and its neighbors by a
constant. For \(i>k+1\) or \(k/2\le i<k-1\),
\(\ell_i/b_i\lesssim1/(|k-i|-1)\), by summing intervening lengths.
For \(i<k/2\) away from the neighbors the intervening length is
at least a constant times \(k\ell_k\), giving
\(\ell_i/b_i\lesssim(ik)^{-1/2}\). Thus
\(\sum_i\min(1,\ell_i^2/b_i^2)=O(1)\).
There are at most three other cells, including the one across zero.
This proves \eqref{e:products}.

To compute the interior limit, fix a phase and write
\(s=\{p(x)-\theta\}\). In the \(2k\) adjacent full cells whose
relative mass coordinates range from \(-k\) to \(k\), the point
\(x\) has coordinate \(s\). For fixed \(k\), Lemma~\ref{l:equil}
gives
\[
 y(u)-x=\frac{u-s}{\rvar(x)}(1+o(1)),\qquad -k\le u\le k
\]
uniformly in the stated interior. In particular the scaled centroid
differences are \(j+1/2-s+o(1)\). Since
\(K(v)=-2\log|v|+C_\lambda+O(v^2)\), the corresponding factors
of \(\ee^{T(x)}P_\theta(x)\) give
\[
 \exp\left(-2\int_{-k}^k\log|u-s|\dd u\right)
       \prod_{j=-k}^{k-1}|s-j-1/2|^2+o(1).
\]
Taking the discrete distances before logarithms permits exact zeros.
The remaining full cells on the same side have absolute potential
discrepancy \(O(1/k)+o(1)\) by the preceding sum, since the index
of the cell containing \(x\) tends uniformly to infinity.
Across the origin use distance \(\gtrsim_\eps L\), bounded cell
widths and total length at most \(2L\). The two partial edge cells
have vanishing contribution since they recede from \(x\).

At \(s=0\) Stirling's formula for \(\Gamma(k+1/2)\) gives the
limit 4. The logarithmic integral changes by \(O(1/k)\)
uniformly on \(0\le s\le1\), and the product relative to its
value at zero is
\[
 \prod_{j=0}^{k-1}\left(1-\frac{s^2}{(j+1/2)^2}\right)^2
                 \longrightarrow \cos^2(\pi s)
\]
uniformly by Euler's product. For example at \(s=0\) the expression
before passage to the limit equals
\(\ee^{-4k\log k+4k}\Gamma(k+1/2)^4/\pi^2\). Taking \(n\) large first and
then \(k\) large gives
\(\ee^T P_\theta=4\cos^2(\pi(p(x)-\theta))+o(1)\).
Averaging the two phases and using \eqref{e:V} proves
\eqref{e:flat}.
\end{proof}

\begin{cor}\label{l:rough}
We have \(E_n\asymp L\ee^{-M}\).
\end{cor}
\begin{proof}
For the upper bound choose one site independently in each unit
cell with law \(\rvar(y)\dd y\) on that cell. The expected squared
product is \(U_n\). By Theorem~\ref{t:exact} and
\eqref{e:products}, \(E_n\le\int wU_n\lesssim L\ee^{-M}\),
using \eqref{e:outside} off the support. This is a bound on a
deterministic minimum.

For any choice of \(n\) sites let \(\nu_L\) be the probability
from Lemma~\ref{l:equil}. The maximum property of its potential
gives \(\int(V+\sum_i K(\,\cdot-y_i))\dd\nu_L\le M\).
Since \(w\gtrsim\ee^{-V}\), Jensen's inequality yields
\[
 \int wB^2\gtrsim
 2Z_L\exp\left(-M-\int\log D_L\dd\nu_L\right)
 \gtrsim L\ee^{-M}.
\]
Here \(\int D_L\log D_L=O(1)\) as in Lemma~\ref{l:scales}.
\end{proof}

\section{Bounds on the outermost optimal sites}\label{s:edge}

\begin{prop}\label{p:edge}
Every minimizing product for \(E_n\) satisfies
\[
                    |y_i|\le L+C m^{-2/3}.
\]
\end{prop}
\begin{proof}
Let \(B_i=B/b_{y_i}\). Deleting one site costs
\begin{equation}\label{e:delete}
 D_i=\int_\R w B_i^2(1-b_{y_i}^2)
      \ge E_{n-1}-E_n\gtrsim\ee^{-M}.
\end{equation}
For the last inequality take a minimizer at \(n-1\). By the tail
estimate and Corollary~\ref{l:rough}, at least half its error lies
in \([-2L,2L]\). Some interval of length one carries
\(\gtrsim E_{n-1}/L\). A factor at its center removes a fixed
fraction of that mass, and \(E_{n-1}\ge E_n\).

Suppose \(y_i=L+t,\ t>0\). By stationarity
\begin{equation}\label{e:force}
        \int_\R wB_i^2 b_{y_i}(1-b_{y_i}^2)=0.
\end{equation}
Set
\[
 J=\int_{-L}^L\ee^M w(x)B_i(x)^2\ee^{-\lambda(L-x)}\dd x .
\]
The negative part of \eqref{e:force} after multiplication by
\(\ee^M\) is at least \(c_1\ee^{-\lambda t}\min(t,1)J\)
in magnitude. We compare the positive part to the same \(J\).

Cut the strip along \([-L,L]\) and continue from the right real ray
the functions
\[
 \B(z)=\exp\left(\int_{-L}^L\log b_y(z)\,\rvar(y)\dd y\right),
 \qquad F_i(z)=B_i(z)/\B(z).
\]
A loop winds equally about every point of the slit and the mass is
the integer \(n\). Thus \(\B\) is single-valued and zero-free off
the slit. Its modulus is one on the strip boundary. The two traces
on the slit are conjugates with squared modulus
\(\ee^{-K*\rvar}\). Consequently
\begin{align*}
 |F_{i,+}(x)|^2&\asymp\ee^M w(x)B_i(x)^2
                      &&(-L<x<L),\\
 \ee^M w(L+s)B_i(L+s)^2&\asymp\ee^{-\Psi(s)}|F_i(L+s)|^2
                      &&(s>0).
\end{align*}
Integrate \(F_i(z)\lambda/\sinh(\lambda(z-L-s))\) around the
slit domain. The upper and lower edges cost \(O(1)\) since
\(|F_i|=1\) there. The vertical ends vanish and so do small arcs
at the tips, since for fixed \(n\) the modulus tends to one at
infinity and the potential is bounded near the slit. This gives
\[
 |F_i(L+s)|\le C+C\int_0^{2L}
       \frac{|F_{i,+}(L-h)|}{\sinh(\lambda(s+h))}\dd h .
\]
Put \(u(h)=\ee^{-\lambda h/2}|F_{i,+}(L-h)|\), extended by zero.
Then \(\norm u_2^2\asymp J\). Its kernel is bounded by \(C/(s+h)\)
and, for \(s\ge1\), by \(C\ee^{-\lambda s-\lambda h/2}\).
Cauchy--Schwarz gives
\begin{equation}\label{e:point}
 |F_i(L+s)|^2\le
 \begin{cases}
 C(1+J/s),&s>0,\\
 C(1+J\ee^{-2\lambda s}),&s\ge1 .
 \end{cases}
\end{equation}
Near zero use also the integral estimate
\begin{equation}\label{e:schur}
 \int_0^1 b(s)|F_i(L+s)|^2\dd s
       \le C\left(\int_0^1 b(s)\dd s+J\right)
                 \qquad (0\le b\le1).
\end{equation}
Indeed \(1/(s+h)\) has \(L^2\)-operator norm at most \(\pi\)
by the Schur test with weight \(h^{-1/2}\), since
\(\int_0^\infty h^{-1/2}\dd h/(s+h)=\pi s^{-1/2}\).
This step avoids integrating the term \(J/s\) at zero.

First suppose \(m\to\infty\). In \(\ee^M D_i\) the left tail
\(x<-L\) contributes \(O(L\ee^{-2\lambda L})\), since
\(B_i^2\lesssim B^2\) there. The support contributes \(O(J)\).
On the right use \eqref{e:schur} with \(b=\ee^{-\Psi}\) and
\eqref{e:point} for \(s\ge1\). Thus \eqref{e:delete} gives
\[
 0<c_2\le C(J+m^{-2/3})+o(1),\qquad J\gtrsim1 .
\]
For \(s>t\), \(b_{y_i}(L+s)(1-b_{y_i}(L+s)^2)
 \le Cs\ee^{\lambda(s-t)}\). Comparison in \eqref{e:force}
using \eqref{e:point} now gives
\[
 \min(1,t)J\lesssim
 \int_t^\infty \ee^{\lambda s-\Psi(s)}(s+J)\dd s
      \lesssim m^{-4/3}+Jm^{-2/3}.
\]
Use \eqref{e:outside} and set \(v=m^{2/3}s\) below 1.
This proves the required bound.

It remains to consider \(\rho=1\), where \(m\asymp1\).
Suppose along a subsequence \(t\to\infty\). The support and
\(0<s<1\) contribute \(O(\ee^{-\lambda t}(1+J))\)
to \(\ee^M D_i\), by \eqref{e:schur}. For \(s\ge1\) the bound is
\[
 C\int_1^\infty \ee^{-c_3s}(1+J\ee^{-2\lambda s})
          \ee^{-\lambda|t-s|}\dd s
       \le o(1)+C'J\ee^{-\lambda t}.
\]
The left tail is still negligible. Hence \(J\gtrsim\ee^{\lambda t}\).
The positive part of the scaled \eqref{e:force} is at most
\(C\ee^{-c_3t}(1+J\ee^{-2\lambda t})\), which is
\(o(\ee^{-\lambda t}J)\), a contradiction. Reflecting \(w\) and
the sites gives the other edge.
\end{proof}

\section{Limit of the weights on the original samples}\label{s:weights}

Fix any optimal noiseless rule. We use \(a_i=w(y_i)v_i>0\)
and the exact error bound
\begin{equation}\label{e:test}
 \left|\int_\R wG-\sum_i a_iG(y_i)\right|
                      \le E_n\norm G_\infty .
\end{equation}

\begin{lem}\label{l:mass}
Uniformly over the optimal rules, \(\sum_i v_i=O(L)\).
For \(u=0,L,-L\) and \(0<\eps<1/4\),
\[
 \limsup_{n\to\infty}\frac1L
   \sum_{|y_i-u|\le2\eps L}v_i\le C\eps ,
\]
with \(C\) independent of \(\eps\).
\end{lem}
\begin{proof}
The lower bound for \(U_n\), Proposition~\ref{p:edge} and
\eqref{e:outside} give \(w(y_i)U_n(y_i)\gtrsim\ee^{-M}\).
When \(m\) is bounded, use
\(\Psi(s)\le V(L+s)-V(L)\) for bounded \(s\), since the
potential decreases beyond the edge. Taking \(G=U_n\) in
\eqref{e:test} proves the total bound.

Fix \(H_0>1\) and choose the largest \(N\) with \(M_N\le M-H_0\).
Then \(M_N=M-H_0+o(1)\), \(L_N\sim L\), and
\(L-L_N=O(H_0/m)\) by Lemma~\ref{l:scales}.
Indeed \(V'(L_N)\asymp V'(L)\) by the SE scales or the DE
comparison \(V'(L_N)\asymp M_N\).
If \(m\to\infty\), for each fixed \(H_0\) this shift is
\(o(m^{-2/3})\). Hence for all large \(n\),
\begin{equation}\label{e:lowerU}
 w(y_i)U_N(y_i)\ge c_4\ee^{-M_N}
\end{equation}
at every site, with \(c_4>0\) independent of \(H_0\), by the same
edge estimate. For \(\rho=1\) this holds at least for
\(|y_i|\le L_N\).

Test \eqref{e:test} with
\(G(z)=U_N(z)\exp(-(z-u)^2/(\eps L)^2)\). Its norm is at most 2
for large \(n\), the Gaussian is at least \(\ee^{-4}\) in the
window, and \(\int wG\lesssim\eps L\ee^{-M_N}\) by
\eqref{e:products}. At sites covered by \eqref{e:lowerU} the
window mass divided by \(L\) therefore has upper limit bounded by
\(C(\eps+\ee^{-H_0})\).

For \(\rho=1\) the remaining sites have
\(\big||y_i|-L\big|\le C_{H_0}\). At the right edge use
\(g(z)=\exp(-(z-L)^2)\). Since \(V\) is Lipschitz and
\(M-V(L)=O(1)\),
\[
 \int wg=O(\ee^{-M}),\qquad
 w(y_i)g(y_i)\gtrsim_{H_0}\ee^{-M}
                   \quad(|y_i-L|\le C_{H_0}).
\]
Use \eqref{e:local} here. The Poisson average is at most
\(C\ee^{-\lambda|x-L|}\) by Gaussian integrability.
On \(|x-L|\le K_0\) the integral of \(wB^2\) is
\(O_{K_0}(\ee^{-M})\), and outside, its contribution to the
remainder is at most \(C\ee^{-\lambda K_0} E_n\).
First let \(n\) and then \(K_0\) tend to infinity. The remainder
is \(o(L\ee^{-M})\), so the omitted sites at this edge have
weight \(o_{H_0}(L)\) for each fixed \(H_0\). The left edge is
identical. Now let \(H_0\to\infty\).
\end{proof}

\begin{proof}[Proof of \eqref{e:measure}]
Choose instead \(M_N=M-\sqrt M+o(1)\) by rounding down in the
level, so that \(L_N\sim L\). First take
\(\phi(t)=\ee^{-t^2}p(t)\) for a polynomial \(p\).
The strip norm of \(A_N(z)\phi(z/L)\) is bounded independently
of \(n\). In \eqref{e:test} the error is \(o(L\ee^{-M_N})\).
On \(J_\eps(L)\subset J_{\eps/2}(L_N)\) we have
\(\ee^{M_N}w A_N=2c+o(1)\) uniformly by \eqref{e:flat}.
Elsewhere the same expression is bounded. The scaled integral off
this set, divided by \(L\), is \(O_\phi(\eps)+o(1)\) in absolute
value by \eqref{e:outside}. The corresponding sum has the same
bound by Lemma~\ref{l:mass} and Proposition~\ref{p:edge}.
Thus, upon multiplying \eqref{e:test} by \(\ee^{M_N}/L\)
and shrinking the three omitted intervals, we obtain
\[
 2c\left(\frac1L\sum_i v_i\phi(y_i/L)-
            \int_{-1}^1\phi(t)\dd t\right)\longrightarrow0.
\]
Eventually all \(y_i/L\) lie in \([-2,2]\). Polynomial
approximation of \(\phi(t)\ee^{t^2}\) on this interval and
the uniform mass bound give the result for every continuous
\(\phi\).
\end{proof}

\section{The increment at every noise scale}\label{s:increment}

\begin{proof}[Proof of \eqref{e:cost}]
Put \(D=\log(1/\delta)\), \(T=\min(M,D)\).
For the upper bound take \(j=n\) if \(M\le D+\sqrt D\).
Otherwise take the first \(j\) with \(M_j\ge D+\sqrt D\).
Lemma~\ref{l:scales} gives \(j\le n\), \(j\to\infty\) and
\(L_j/R\to1\) in either case, using \(V^{-1}(M_k)\sim L_k\).
In the second case \(E_j=o(\delta L_j)\) by
Corollary~\ref{l:rough}. Apply an optimal exact-data \(j\)-point
rule to the noisy data. By \eqref{e:measure}, uniform continuity
of \(q\) on compact intervals and the bound on the sites,
\[
 E_{n,q}(\delta)-E_n
 \le E_j-E_n+\delta\sum_{i=1}^j v_i q(y_i/R)
 \le \delta R\left(\int_{-1}^1 q(t)\dd t+o(1)\right).
\]

For the lower bound take the largest \(N\) with
\(M_N\le T-\sqrt T\). Then
\[
 M_N=T-\sqrt T+o(1),\qquad L_N\sim R.
\]
Fix \(0<\eps<1/8\) and write \(q_*=\inf q\).
Convolve
\((1-\eps)q(t)\mathbf1_{\{3\eps/2\le |t|\le1-3\eps/2\}}\)
with a sufficiently narrow normalized Gaussian. The resulting
entire function \(\chi\) is nonnegative on \(\R\) and satisfies
\[
\begin{aligned}
 \chi(t)&\le q(t)-\eps q_*/2 &&(\eps\le|t|\le1-\eps),\\
 \chi(t)&=q(t)+O(\eps) &&(2\eps\le|t|\le1-2\eps),\\
 \chi(t)&\le\eps &&(|t|\le\eps\ \text{or}\ |t|\ge1-\eps).
\end{aligned}
\]
Indeed, uniform continuity controls convolution on the compact
interval, and the excluded pieces in the last two estimates are
at least \(\eps/2\) away. The strip norm of \(\chi(z/L_N)\) is at
most \(2\sup q\) for sufficiently large \(N\) at fixed \(\eps\).

Set
\[
 g(z)=\frac{\delta\ee^{M_N}}{2c+\eps}\,
                  A_N(z)\chi(z/L_N),\qquad \eta=\norm g_\infty .
\]
On \(J_\eps(L_N)\), \eqref{e:flat} and \(L_N/R\to1\) give
\(0\le wg\le\delta q(x/R)\). Outside, use
\(wA_N\le C\ee^{-M_N}\) and choose \(\eps\) small enough that
\(C\eps/(2c+\eps)\le q_*\). Thus the same bound holds everywhere.
Moreover \(\eta=O(\delta\ee^{M_N})=o(1)\) and the inner region
gives
\[
 \int wg\ \ge\ \delta L_N\left(
             \int_{-1}^1 q(t)\dd t-O(\eps)-o(1)\right).
\]

For any algorithm take its zero-path product \(B\), padding as
before. Use the two inputs
\[
                 H_\pm=\pm\big((1-\eta)B^2+g\big).
\]
They have strip norm at most one and their readings can all be
zero. The error is at least \((1-\eta)E_n+\int wg\). Crucially,
\[
 \eta E_n\lesssim\delta L\ee^{M_N-M}=o(\delta L_N).
\]
For \(M\le2T\), \(L/L_N\) stays bounded and \(M-M_N\ge\sqrt T\).
For \(M>2T\), the loss has the factor \(\ee^{-M/2}\) or smaller
and \(L\) grows at most polynomially in \(M\).
After the joint limit let \(\eps\downarrow0\). This proves the
lower bound and finishes Theorem~\ref{t:main}.
\end{proof}

\section{Comparisons using the sharp noiseless equivalent}\label{s:comparison}

Here we record two consequences of adding the input
\begin{equation}\label{e:prior}
              E_n\sim4cL_n\ee^{-M_n}
\end{equation}
from \cite[Theorem~1.1]{Sharp}. For example, take \(q=1\) and
\(\delta=z_n\ee^{-M_n}\), where \(z_n>0\) and
\(\log z_n=o(M_n)\). Then \(R\sim L_n\) and
\[
 \frac{E_{n,1}(\delta)-E_n}{E_n}\sim\frac{z_n}{2c}.
\]
In particular \(\delta=\ee^{-M_n}\) multiplies the limiting
error scale by \(1+1/(2c)\). The exact minimizing level matters
inside this exponential.

The second consequence is
\[
 \sup_{0\le r<1}\left|\frac{F_n(r)}{E_n}-1\right|\longrightarrow0 .
\]
To see this, take a minimizer \(B\) for \(F_n(r)\).
Then \(\int wB^2\le2E_n\), uniformly in \(r\).
For fixed \(0<\eps<1/4\), \(B=o(1)\) uniformly on
\(|x|\le(1-\eps)L\). Otherwise a Cauchy derivative bound would
keep its modulus away from zero on a fixed interval where
\(w\gtrsim\ee^{-V((1-\eps/2)L)}\), contradicting the integral bound.
Put \(k=O(\eps L+1)\) additional sites in the two regions
\((1-\eps)L\le|x|\le(1+\eps)L\) with fixed spacing small enough
that their squared product \(C_k^2\le1/2\) throughout these regions.
Using the tail bound elsewhere gives
\[
 E_{n+k}\le\int w B^2 C_k^2\le(1+o(1))F_n(r)+o(E_n).
\]
By \eqref{e:slope} and \eqref{e:prior},
\(E_{n+k}/E_n=\exp(-\pi d k/L)+o(1)\) for \(k=O(L)\).
Letting \(\eps\downarrow0\) gives the claim since \(F_n(r)\le E_n\).
This estimates the excess over \(rW\) in \eqref{e:exact} even if
\(r\) approaches one.

\begin{ex}[Derivation of the opening comparison]\label{ex:disknoise}
For the disk in Example~\ref{ex:two}, \(u=\tanh x\) maps the strip
of half-width \(d=\pi/4\) conformally onto the disk.
Take \(w(x)=\operatorname{sech}^2x\) and \(H(x)=h(\tanh x)\).
Reading \(h(u)\) with tolerance \(\delta_n=\exp(-\pi\sqrt n)\)
amounts to reading \(f(x)\) with tolerance \(\delta_n w(x)\).
Here \(W=2\), so the bounds following Theorem~\ref{t:exact} give
\(Q_n(\delta_n)-E_n\sim 2\delta_n\).
For direct readings of \(f\) the absolute tolerance is \(\delta_n\)
everywhere. We have \(\beta=2\) and \(V(x)=2\sqrt{1+x^2}\), hence
\(L_n\sim R_{\delta_n}\sim\pi\sqrt n/2\). Theorem~\ref{t:main}
gives \(E_{n,1}(\delta_n)-E_n\sim\pi\sqrt n\,\delta_n\).
Since \(E_n\sim8\pi\sqrt n\,\delta_n\) by \cite[Eq.~(1.1)]{Sharp},
the two relative increments tend to \(0\) and \(1/8\), respectively.
\end{ex}

All bounds concern the number and accuracy of samples. They
leave open the cost of generating an optimal rule and the
roundoff incurred in applying it.

\subsection*{Verification files}
The file \texttt{anc/README.txt} describes the nine checks.
The programs \texttt{anc/opening.py} and \texttt{anc/disk\_model.py}
check the arithmetic of the opening comparison. The program
\texttt{anc/two\_nodes.py} certifies the intervals in
Example~\ref{ex:two}. The limit theorems have analytic proofs.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening comparison of two measurement models for the same disk integral and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}